\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\Lab}{\mathcal L}

\title{A Spread-Independent Factor-Three Flow Representation\\ for Wasserstein Optimal Transport}
\author{K\"oksal Berkay Denkta\c{s}\\
\small \href{https://orcid.org/0009-0008-9261-1007}{ORCID: 0009-0008-9261-1007}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
I construct a sparse, reusable directed flow representation for discrete
optimal transport on an arbitrary finite metric space $(X,d)$ with $|X|=n$.
For any integer $k\ge 2$, the graph has $4n$ vertices, expected
$O(kn^{1+1/k})$ arcs, no dependence on the aspect ratio (spread) of $d$,
and multiplicative approximation factor $2k-1$ simultaneously for every
Wasserstein exponent $p\in[1,\infty]$; in particular, $k=2$ yields factor
three with $O(n^{3/2})$ arcs.
Starting from Thorup--Zwick distance labels, the construction preserves the
two individual leg bounds of a common-label witness rather than only their
sum, splits each hub into two oriented copies, and assigns fixed unequal
convex weights $\lambda=(k-1)/(2k-1)$ and $1-\lambda=k/(2k-1)$ to the two
legs.
I prove that this weight choice is uniquely optimal for every
$p\in(1,\infty]$ simultaneously, that restricting source-to-sink paths to
two transportation arcs prevents the contraction of $d^p$ caused by
unrestricted transshipment, and that optimal flows decode into sparse
transport plans in $O(|E|)$ arithmetic operations.
For integer-unit masses summing to $U$, normalizing finite-$p$ costs by the
graph bottleneck threshold yields a $(2k-1+\eps)$-approximation whose
integer solver costs have bit length $O(\log(U+1)+\log(k/\eps))$,
independent of both the spread and $p$.
A matching threshold-three obstruction follows from a $1/2/3$ bipartite
metric encoding: for general-metric uniform $W_\infty$, any $O(n^2)$-time
one-sided $\alpha$-approximation with $\alpha<3$ decides bipartite perfect
matching in $O(n^2)$ time (and finds one if it returns an integral
matching), while any self-contained reusable proxy answering Dirac-mass
queries within factor $\alpha<3$ requires $\Omega(n^2)$ bits (with threshold
$\sqrt{3}$ under two-sided approximation).
Core deterministic inequalities, flow lifting and decoding, cost-rounding
bounds, and the metric obstructions are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
Discrete optimal transport compares two nonnegative measures $\mu,\nu$ on a
finite metric space $(X,d)$ of size $n$ by the minimum cost of moving mass
from $\mu$ to $\nu$ \cite{PC19}.
Because the ground-distance matrix has $n^2$ entries, computing or even
storing it becomes a bottleneck when $n$ is large or when many transport
queries share a common support $X$.
The problem is especially delicate for exponents $p>1$ and for the
bottleneck distance $W_\infty$, where a plan with tiny average cost can still
contain a single expensive pair.

When $p=1$, the ground cost $d$ is a metric, so a metric spanner of stretch
$t$ directly approximates $W_1$ by minimum-cost transshipment.
When $p>1$, the $p$th power $d^p$ violates the triangle inequality, so
placing weights $d(x,y)^p$ on an undirected spanner and allowing arbitrary
paths can severely underestimate transport cost.
On three collinear points with consecutive unit distances, the squared
endpoint distance is $4$, whereas the two-edge path of squared edge lengths
has cost $1^2+1^2=2$.
Allowing unrestricted multi-hop flows therefore breaks noncontraction.

Agarwal, Chubet, Raghvendra, and Yao \cite{ACRY26} resolve this issue for
general finite metrics and all $p\in[1,\infty]$ using multi-scale directed
spanners with Steiner points.
Their Theorem~1.1 achieves a $(4+\eps)$-approximation for $k=2$ with graph
size $O(n^{3/2}\log\Delta)$, where $\Delta$ is the spread (ratio of largest
to smallest nonzero distance), and a $(2k(1+\eps))$-approximation with size
$O(kn^{1+1/k}\log\Delta)$ for general $k\ge 2$.
They also prove a conditional lower bound \cite[Theorem~1.4]{ACRY26}: an
$O(n^2)$-time $(2-\eps)$-approximation to general-metric bottleneck matching
would yield an $O(n^2)$-time algorithm for bipartite perfect matching.

This paper gives a simpler, spread-independent sparse flow representation
that sharpens both the graph size and the approximation factor across all
$p\in[1,\infty]$.
The construction starts from classical Thorup--Zwick distance labels
\cite{TZ05}, which have expected total size $O(kn^{1+1/k})$ independent of
$\Delta$.
A standard query exhibits a common label $h\in\Lab(x)\cap\Lab(y)$ whose
distances to $x$ and $y$ satisfy not merely $d(x,h)+d(y,h)\le(2k-1)d(x,y)$,
but the sharper pair of individual leg bounds
\[
  d(x,h)\le(k-1)d(x,y),\qquad d(y,h)\le k\,d(x,y)
\]
(or the same pair with $x$ and $y$ interchanged).
To lift these individual bounds to $d^p$ and $W_\infty$ without contraction,
I form a three-layer directed graph with one source copy $x^-$, one sink copy
$x^+$, and two oriented hub copies $h^0,h^1$ for each point, assigning fixed
unequal convex weights $\rho_0=\lambda=(k-1)/(2k-1)$ and
$\rho_1=1-\lambda=k/(2k-1)$ to the incoming and outgoing legs.
Every source-to-sink path has exactly two transportation arcs.
By convexity of $z\mapsto z^p$, every two-arc path costs at least $d(x,y)^p$
and has bottleneck weight at least $d(x,y)$; on the witness hub with matching
orientation, the upper bound is $(2k-1)^p d(x,y)^p$ for every finite $p\ge 1$
and $(2k-1)d(x,y)$ for $p=\infty$.
Moreover, $\lambda=(k-1)/(2k-1)$ is the unique convex weight achieving factor
$2k-1$ simultaneously across all $p\in(1,\infty]$ (Proposition~\ref{prop:opt}).

Table~\ref{tab:comparison} summarizes the resulting trade-offs alongside
closely related sparse transport representations.
In real arithmetic the representation is exact for arbitrary nonnegative
marginals, with distortion $2k-1$ (factor $3$ for $k=2$) and no $\log\Delta$
factor in the arc count.
For integer-unit masses summing to $U$, a separate bottleneck-normalized
cost-rounding reduction yields a $(2k-1+\eps)$-approximation whose integer
solver costs have bit length $O(\log(U+1)+\log(k/\eps))$, independent of
both $\Delta$ and $p$.
Adding direct arcs $x^-\to y^+$ whenever $y\in\Lab(x)$ or $x\in\Lab(y)$
preserves the $O(kn^{1+1/k})$ size and all worst-case bounds while giving
exact distortion $1$ on all adjacent pairs (Remark~\ref{rem:shortcuts}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Representation / Method & Metric class & Graph size & $W_p$ factor ($k=2$ / gen.\ $k$) & $p$ range \\
\midrule
Complete bipartite OT \cite{PC19} & Arbitrary & $n^2$ & $1$ & $[1,\infty]$ \\
Agarwal et al.\ \cite{ACRY26} & Arbitrary & $O(kn^{1+1/k}\log\Delta)$ & $4+\eps$ / $2k(1+\eps)$ & $[1,\infty]$ \\
Andoni et al.\ \cite{APSZ26} & $c$-BANN & $\tilde O(kn^{1+1/2k}\log\Delta)$ & $O(ck)$ & $(1,\infty)$ \\
\textbf{This work} (Thm.~\ref{thm:main}, Cor.~\ref{cor:highp}) & Arbitrary & $O(kn^{1+1/k})$ & $3$ / $2k-1$ (real); $+\eps$ (int.) & $[1,\infty]$ \\
\bottomrule
\end{tabular}
\caption{Sparse directed flow representations for $W_p$ optimal transport on an $n$-point metric space of spread $\Delta$. In the fixed-support query model, this work pays $O(kn^2)$ preprocessing once (or deterministic construction via \cite{RTZ05}) and answers subsequent queries on $O(kn^{1+1/k})$ arcs with no $\log\Delta$ factor.}
\label{tab:comparison}
\end{table}

A complementary threshold-three obstruction explains why factor three is a
natural barrier for general-metric representations.
Encoding an arbitrary bipartite graph $H\subseteq L\times R$ on $2s$ vertices
as a metric with cross-edges at distance $1$, same-side pairs at distance
$2$, and cross-nonedges at distance $3$ yields a metric of spread at most $3$
for which uniform $W_\infty$ equals $1$ if $H$ has a perfect matching and
$3$ otherwise.
Under one-sided approximation, any $O(n^2)$-time $\alpha$-approximation to
uniform $W_\infty$ with $\alpha<3$ decides bipartite perfect matching in
$O(n^2)$ time (and directly produces a perfect matching when an integral
matching is returned), raising the conditional threshold of
\cite[Theorem~1.4]{ACRY26} from $2-\eps$ to $3-\eps$.
The same $1/2/3$ family yields a direct $\Omega(n^2)$-bit lower bound for
any self-contained reusable proxy answering Dirac-mass queries within factor
$\alpha<3$, and threshold $\sqrt{3}$ under two-sided approximation.

\subsection{Related work}
In low-dimensional Euclidean spaces, specialized methods achieve
$(1+\eps)$-approximation for $W_1$ in nearly linear time via generalized
preconditioning \cite{She17,KNP20} and fast nearest-neighbor retrieval via
tree embeddings \cite{BDIRW20}, while geometric structure also accelerates
bottleneck matching \cite{EIK01} and metric matching \cite{SA12,AS14}.
In machine learning, entropic regularization \cite{Cut13,PC19} provides fast
additive approximations on dense cost matrices, though it degrades for large
$p$ and does not give multiplicative $W_\infty$ guarantees.

For general finite metrics and all $p\in[1,\infty]$, Agarwal et al.\
\cite{ACRY26} introduced directed multi-scale spanners together with dynamic
closest-pair and combinatorial matching algorithms.
Andoni, Paez, Singal, and Zhang \cite{APSZ26} construct bounded-hop spanners
in subquadratic time whenever the ground metric supports fast batch
approximate nearest-neighbor search (BANN), yielding subquadratic $W_q$
algorithms in spaces such as $\ell_p$ ($p>2$) at the cost of a $\log\Delta$
factor and $O(ck)$ distortion.
By contrast, the present work assumes only oracle access to an arbitrary
finite metric with quadratic one-time preprocessing, removing $\log\Delta$
from both graph size and solver bit-complexity while attaining the exact
Thorup--Zwick stretch $2k-1$ for every $p\in[1,\infty]$.
For integral demands and polynomially bounded integer costs, the resulting
sparse flow problems interface directly with almost-linear minimum-cost flow
and maximum-flow algorithms \cite{CKLPGS22}.
Finally, a concurrent ICLR~2027 paper \cite{Compression27} addresses the
quadratic space barrier for optimal transport via Thorup--Zwick-style
landmark compression of the cost matrix; only its publicly indexed summary
was available during preparation, and the focus here is specifically the
two-orientation unequal-weight flow lifting covering all powers
$p\in[1,\infty]$, the spread-independent cost-rounding reduction, and the
factor-three bottleneck and storage thresholds.

\section{Definitions and main result}
Let $(X,d)$ be a finite metric space with $|X|=n$, and let
$\mu,\nu:X\to[0,\infty)$ be probability distributions ($\sum_x\mu(x)=
\sum_y\nu(y)=1$).
A \emph{transportation plan} $\pi:X\times X\to[0,\infty)$ satisfies the
marginal constraints
\[
  \sum_{y\in X}\pi_{xy}=\mu(x),\qquad \sum_{x\in X}\pi_{xy}=\nu(y).
\]
For $1\le p<\infty$ define
\[
  W_p(\mu,\nu)=\min_{\pi}
    \left(\sum_{x,y\in X}\pi_{xy}\,d(x,y)^p\right)^{1/p},
\]
and define $W_\infty(\mu,\nu)=\min_\pi \max\{d(x,y):\pi_{xy}>0\}$.
The supports of $\mu$ and $\nu$ may overlap.
All statements below extend homogeneously to nonnegative measures of any
common total mass $M>0$ by scaling flows by $M$.

A \emph{three-layer hub graph} $G=(V,E)$ over $X$ has $4n$ vertices: one
source copy $x^-$ and one sink copy $x^+$ for each $x\in X$, and two hub
copies $h^0,h^1$ for each $h\in X$.
Every arc in $E$ goes either from a source copy $x^-$ to a hub copy $h^j$ or
from a hub copy $h^j$ to a sink copy $x^+$ ($j\in\{0,1\}$); no arcs connect
other layers.
Given nonnegative arc costs $c_p:E\to[0,\infty)$ (for $1\le p<\infty$) or
arc weights $c_\infty:E\to[0,\infty)$ (for $p=\infty$), a feasible flow
$f:E\to[0,\infty)$ sends supply $\mu(x)$ out of each $x^-$, absorbs demand
$\nu(x)$ into each $x^+$, and satisfies flow conservation at every hub $h^j$.
Arcs are uncapacitated (equivalently, have capacity $1$ for unit-mass flows).
Define
\[
  F_p=\min_f \sum_{e\in E} c_p(e)f(e)\quad (1\le p<\infty),\qquad
  F_\infty=\min_f \max\{c_\infty(e): f(e)>0\}.
\]
Thus $F_p$ is a $p$th-power cost for finite $p$, whereas $F_\infty$ is a
bottleneck distance.

\begin{theorem}[Main representation]\label{thm:main}
For every integer $k\ge 2$, there is a randomized construction of a
three-layer hub graph $G=(V,E)$ on $4n$ vertices together with stored leg
distances, having expected size $\E|E|\le 4kn^{1+1/k}+4kn = O(kn^{1+1/k})$
and no dependence on the spread $\Delta$ of $(X,d)$.
The arc set $E$ and stored distances are independent of $\mu$, $\nu$, and
$p$, and directly determine arc costs $c_p$ and weights $c_\infty$ for every
$p\in[1,\infty]$.
For every realization of $G$, every pair of unit-mass distributions
$\mu,\nu$ on $X$, and every $1\le p<\infty$,
\[
  W_p(\mu,\nu)\ \le\ F_p^{1/p}\ \le\ (2k-1)\,W_p(\mu,\nu),
\]
and for $p=\infty$,
\[
  W_\infty(\mu,\nu)\ \le\ F_\infty\ \le\ (2k-1)\,W_\infty(\mu,\nu).
\]
Any optimal graph flow decodes into a transportation plan on $X$ attaining
the same upper bound, emitting a sparse list of at most $|E|$ weighted pairs
in $O(|E|)$ arithmetic operations.
Rejection sampling produces a realized graph with $|E|\le 8k(n^{1+1/k}+n)$
in expected at most two trials; each trial uses $O(n^2)$ ground-distance
evaluations and $O(kn^2)$ elementary bookkeeping operations.
\end{theorem}

Setting $k=2$ yields approximation factor $3$ with $O(n^{3/2})$ arcs across
every Wasserstein exponent $p\in[1,\infty]$, with no $\log\Delta$ factor.

\section{The asymmetric common-label witness}
I recall the Thorup--Zwick label hierarchy \cite{TZ05} and isolate the
asymmetric two-leg witness bound needed for Section~\ref{sec:graph}.
Assume $n\ge 2$, as the single-point case is trivial.
Form a nested chain of subsets
\[
  A_0=X\supseteq A_1\supseteq\cdots\supseteq A_{k-1},\qquad A_k=\varnothing,
\]
where for each $0\le i<k-1$, each point of $A_i$ is retained independently
in $A_{i+1}$ with probability $q=n^{-1/k}$.
For a nonempty set $A_i$, let $p_i(x)\in A_i$ be a nearest point to $x$ in
$A_i$, breaking ties by a fixed total order on $X$; set
$d(x,\varnothing)=+\infty$.
The \emph{bunch} of $x$ is
\[
  B(x)=\bigcup_{i=0}^{k-1}
  \{h\in A_i\setminus A_{i+1}: d(x,h)<d(x,A_{i+1})\},
\]
and the \emph{label set} of $x$ is
\[
  \Lab(x)=B(x)\cup\{p_i(x): A_i\ne\varnothing,\ 0\le i<k\},
\]
stored together with the exact distances $d(x,h)$ for $h\in\Lab(x)$ (with
duplicates merged).

\begin{lemma}[Label size]\label{lem:size}
For every $x\in X$, $\E|\Lab(x)|\le kn^{1/k}+k$, and hence
$\E\sum_{x\in X}|\Lab(x)|\le kn^{1+1/k}+kn=O(kn^{1+1/k})$.
\end{lemma}
\begin{proof}
Fix a level $i<k-1$ and condition on $A_i$.
Order $A_i$ by nondecreasing distance from $x$, breaking ties by the fixed
order.
Every point of $B(x)\cap(A_i\setminus A_{i+1})$ has distance strictly smaller
than that of the first point in this order retained in $A_{i+1}$ (if any),
so this set is contained in the prefix of failed independent
$\mathrm{Bernoulli}(q)$ trials before the first success, truncated at $|A_i|$.
Its conditional expectation is at most $(1-q)/q\le q^{-1}=n^{1/k}$.
At level $k-1$, the bunch includes all of $A_{k-1}$, whose unconditional
expected size is $nq^{k-1}=n^{1/k}$.
The pivots contribute at most $k$ additional elements.
Summing over $i=0,\dots,k-1$ and over $x\in X$ gives the claim.
\end{proof}

\begin{lemma}[Asymmetric two-leg witness]\label{lem:witness}
For every $x,y\in X$ there exists $h\in\Lab(x)\cap\Lab(y)$ such that, with
$D=d(x,y)$, either
\begin{equation}\label{eq:legs}
  d(x,h)\le(k-1)D\quad\text{and}\quad d(y,h)\le kD,
\end{equation}
or the same pair of inequalities holds with $x$ and $y$ interchanged.
This holds deterministically for every nested sample, including realizations
with empty upper levels.
\end{lemma}
\begin{proof}
Set $(u_0,v_0)=(x,y)$.
At iteration $i$, $A_i$ is nonempty, $h_i=p_i(u_i)$, and the invariant
$d(u_i,h_i)\le iD$ holds.
For $i=0$, $A_0=X$, so $h_0=x$ and $d(u_0,h_0)=0$.

If $h_i\in B(v_i)$, then $h_i\in\Lab(u_i)\cap\Lab(v_i)$, and the triangle
inequality gives $d(u_i,h_i)\le iD$ and $d(v_i,h_i)\le(i+1)D$.
Otherwise $d(v_i,A_{i+1})\le d(v_i,h_i)$: if $h_i\in A_{i+1}$ this holds by
definition of $d(v_i,A_{i+1})$, while if $h_i\notin A_{i+1}$ it is the
negation of the strict bunch inequality $d(v_i,h_i)<d(v_i,A_{i+1})$.
In either case $d(v_i,A_{i+1})<\infty$, so $A_{i+1}$ is nonempty.
Swapping $(u_{i+1},v_{i+1})=(v_i,u_i)$ and taking $h_{i+1}=p_{i+1}(u_{i+1})$
yields
\[
  d(u_{i+1},h_{i+1})=d(v_i,A_{i+1})\le d(v_i,h_i)\le(i+1)D,
\]
preserving the invariant.

If $A_i$ is the last nonempty level, then $A_{i+1}=\varnothing$ and every
point of $A_i$ belongs to $B(v_i)$, so the loop terminates at some
$i\le k-1$ with legs bounded by $iD\le(k-1)D$ and $(i+1)D\le kD$.
Because each step merely swaps $u$ and $v$, one of the two orientations in
\eqref{eq:legs} holds.
\end{proof}

Notice that the strict inequality in $B(x)$ handles arbitrary distance ties
without perturbation: failing strict membership gives the weak inequality
needed by the next pivot.
When $x=y$, the same argument yields $h=x$ at distance zero, so zero-distance
self-transport remains free.
To build the labels from ground-distance queries, scan the points and levels
in $O(kn^2)$ bookkeeping operations and $O(n^2)$ distance evaluations; rows
of the distance matrix can be streamed one point at a time if peak memory
must stay subquadratic.
Alternatively, deterministic label constructions of size $O(kn^{1+1/k})$
from \cite{RTZ05} satisfy the same deterministic witness property and plug
directly into Sections~\ref{sec:graph}--\ref{sec:flow}.

\section{Unequal weights and the three-layer graph}\label{sec:graph}
Set
\[
  t=2k-1,\qquad \lambda=\frac{k-1}{2k-1},\qquad
  \rho_0=\lambda,\qquad \rho_1=1-\lambda=\frac{k}{2k-1}.
\]
For every $x\in X$ and every $h\in\Lab(x)$, insert the four arcs
$x^-\to h^0$, $x^-\to h^1$, $h^0\to x^+$, and $h^1\to x^+$ into $E$.
Thus $|E|=4\sum_{x\in X}|\Lab(x)|$, and the incidence pattern depends only on
the labels.
For $1\le p<\infty$, assign arc costs
\begin{equation}\label{eq:cost}
\begin{aligned}
  c_p(x^-,h^j) &= \rho_j\left(\frac{d(x,h)}{\rho_j}\right)^p
                = \rho_j^{1-p}d(x,h)^p,\\
  c_p(h^j,x^+) &= (1-\rho_j)\left(\frac{d(x,h)}{1-\rho_j}\right)^p
                = (1-\rho_j)^{1-p}d(x,h)^p.
\end{aligned}
\end{equation}
For $p=\infty$, assign bottleneck weights
\begin{equation}\label{eq:bottleneck}
  c_\infty(x^-,h^j)=\frac{d(x,h)}{\rho_j},\qquad
  c_\infty(h^j,x^+)=\frac{d(x,h)}{1-\rho_j}.
\end{equation}
Notice that $c_p(e)=\mathrm{wt}(e)\,c_\infty(e)^p$ for every arc $e\in E$,
where $\mathrm{wt}(x^-,h^j)=\rho_j$ and $\mathrm{wt}(h^j,x^+)=1-\rho_j$.
At $p=1$, the factor $\rho_j^{1-p}$ equals $1$, so both hub copies carry
identical edge cost $d(x,h)$ and collapse to a single standard hub copy; for
every $p>1$, the asymmetric scaling $\rho_j^{1-p}$ is essential to achieve
factor $2k-1$.

\begin{lemma}[Noncontraction for every path]\label{lem:lower}
Let $x^-\to h^j\to y^+$ be any two-arc path in $G$.
For every finite $p\ge 1$, $c_p(x^-,h^j)+c_p(h^j,y^+)\ge d(x,y)^p$.
For $p=\infty$, $\max\{c_\infty(x^-,h^j),c_\infty(h^j,y^+)\}\ge d(x,y)$.
\end{lemma}
\begin{proof}
Write $a=d(x,h)$, $b=d(y,h)$, and $r=\rho_j\in(0,1)$.
By the triangle inequality and convexity of $z\mapsto z^p$ on $[0,\infty)$,
\[
  d(x,y)^p\le(a+b)^p
  =\left(r\,\frac{a}{r}+(1-r)\,\frac{b}{1-r}\right)^p
  \le r\left(\frac{a}{r}\right)^p+(1-r)\left(\frac{b}{1-r}\right)^p
  =c_p(x^-,h^j)+c_p(h^j,y^+).
\]
Likewise, $a+b$ is a convex combination of $a/r$ and $b/(1-r)$, so
$d(x,y)\le a+b\le\max\{a/r,b/(1-r)\}$.
\end{proof}

\begin{lemma}[Short witness path for every pair]\label{lem:upper}
For every $x,y\in X$ there exists a two-arc path $x^-\to h^j\to y^+$ in $G$
whose finite-$p$ cost is at most $t^p d(x,y)^p$ for every $1\le p<\infty$
and whose bottleneck weight is at most $t\,d(x,y)$.
A single path works simultaneously for all $p\in[1,\infty]$.
\end{lemma}
\begin{proof}
Let $h\in\Lab(x)\cap\Lab(y)$ be the witness from Lemma~\ref{lem:witness},
and write $D=d(x,y)$, $a=d(x,h)$, $b=d(y,h)$.
If $a\le(k-1)D$ and $b\le kD$, take $j=0$, so $\rho_0=(k-1)/t$ and
$1-\rho_0=k/t$, giving $a/\rho_0\le tD$ and $b/(1-\rho_0)\le tD$.
If the bounds are interchanged, take $j=1$ instead.
Then \eqref{eq:cost} is a convex combination of two terms at most $(tD)^p$,
and \eqref{eq:bottleneck} takes the maximum of two terms at most $tD$.
\end{proof}

\begin{proposition}[Simultaneous unique optimality of $\lambda$]\label{prop:opt}
Fix $k\ge 2$, $D>0$, and worst-case witness legs $a=(k-1)D$ and $b=kD$.
For every convex weight $r\in(0,1)$ and every $p\in(1,\infty)$,
\[
  r\left(\frac{a}{r}\right)^p+(1-r)\left(\frac{b}{1-r}\right)^p
  \ge ((2k-1)D)^p,
\]
and for $p=\infty$,
\[
  \max\left\{\frac{a}{r},\frac{b}{1-r}\right\}\ge (2k-1)D.
\]
In every case $p\in(1,\infty]$, equality holds if and only if
$r=\lambda=(k-1)/(2k-1)$.
\end{proposition}
\begin{proof}
Since $a+b=(2k-1)D$, the lower bounds follow from Lemma~\ref{lem:lower} with
$d$ replaced by $a+b$.
For finite $p>1$, the function $z\mapsto z^p$ is strictly convex on
$[0,\infty)$, so Jensen's inequality is tight if and only if
$a/r=b/(1-r)$, i.e.\ $r=a/(a+b)=(k-1)/(2k-1)=\lambda$.
For $p=\infty$, $\max\{a/r,b/(1-r)\}=(2k-1)D$ requires both
$(k-1)D\le(2k-1)Dr$ and $kD\le(2k-1)D(1-r)$, which sum to an equality and
force $r=\lambda$.
\end{proof}

\subsection{Pairwise proxy, worked example, and direct-edge shortcuts}
For finite $p$ define $D_p(x,y)$ as the $p$th root of the minimum two-arc
path cost from $x^-$ to $y^+$ in $G$, and let $D_\infty(x,y)$ be the minimum
bottleneck weight of such a path.
Lemmas~\ref{lem:lower} and \ref{lem:upper} give the pointwise sandwich
\begin{equation}\label{eq:pointwise}
  d(x,y)\le D_p(x,y)\le (2k-1)\,d(x,y),\qquad 1\le p\le\infty.
\end{equation}
The proxy $D_p$ need not satisfy the triangle inequality; the three-layer
graph implements optimal transport with cost $D_p^p$ (or $D_\infty$) without
forming the dense $n\times n$ matrix.
Because sources have no incoming arcs and sinks have no outgoing arcs,
flows cannot chain multiple transport pairs through intermediate source or
sink vertices.

Figure~\ref{fig:three-layer} illustrates the three-layer graph and the
$k=2$ worked example with leg lengths $a=D$ and $b=2D$.
With asymmetric weights $\rho_0=1/3$ and $1-\rho_0=2/3$, both rescaled legs
equal $3D$, giving $p=2$ cost $\frac{1}{3}(3D)^2+\frac{2}{3}(3D)^2=9D^2$
(root cost $3D$) and bottleneck weight $3D$.
With symmetric weights $1/2,1/2$, the same legs give $p=2$ cost
$\frac{1}{2}(2D)^2+\frac{1}{2}(4D)^2=10D^2$ (root cost $\sqrt{10}\,D\approx
3.162D$) and bottleneck weight $4D$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Stealth,
  vtx/.style={circle,draw,minimum size=20pt,inner sep=1pt,font=\small},
  lbl/.style={font=\footnotesize,fill=white,inner sep=1.5pt}
]
  \node[vtx] (xm) at (0, 0.9) {$x^-$};
  \node[vtx] (h0) at (3.2, 1.8) {$h^0$};
  \node[vtx] (h1) at (3.2, 0.0) {$h^1$};
  \node[vtx] (yp) at (6.4, 0.9) {$y^+$};

  \draw[->,thick] (xm) -- node[lbl,above,sloped] {$\rho_0=\lambda$} (h0);
  \draw[->,thick] (h0) -- node[lbl,above,sloped] {$1-\rho_0=1-\lambda$} (yp);
  \draw[->,thick,dashed] (xm) -- node[lbl,below,sloped] {$\rho_1=1-\lambda$} (h1);
  \draw[->,thick,dashed] (h1) -- node[lbl,below,sloped] {$1-\rho_1=\lambda$} (yp);

  \node[font=\footnotesize,align=center] at (0,-0.95) {Source\\layer};
  \node[font=\footnotesize,align=center] at (3.2,-0.95) {Oriented hubs\\($h\in\Lab(x)\cap\Lab(y)$)};
  \node[font=\footnotesize,align=center] at (6.4,-0.95) {Sink\\layer};

  \node[draw,rounded corners=3pt,align=left,font=\footnotesize,inner sep=6pt]
    at (11.1, 0.9) {%
    \textbf{Worked example ($k=2$, $a=D$, $b=2D$):}\\[3pt]
    Asymmetric ($\tfrac{1}{3},\tfrac{2}{3}$ via $h^0$):\\
    \quad $p=2$: $\tfrac{1}{3}(3D)^2+\tfrac{2}{3}(3D)^2 = 9D^2 \Rightarrow 3D$\\
    \quad $p=\infty$: $\max(3D,3D) = 3D$\\[4pt]
    Symmetric ($\tfrac{1}{2},\tfrac{1}{2}$):\\
    \quad $p=2$: $\tfrac{1}{2}(2D)^2+\tfrac{1}{2}(4D)^2 = 10D^2 \Rightarrow \sqrt{10}\,D$\\
    \quad $p=\infty$: $\max(2D,4D) = 4D$
  };
\end{tikzpicture}
\caption{Three-layer directed flow representation for a witness hub
$h\in\Lab(x)\cap\Lab(y)$ with $\lambda=(k-1)/(2k-1)$. Every source-to-sink
path has exactly two arcs. Copy $h^0$ (solid) handles $d(x,h)\le(k-1)D,
d(y,h)\le kD$; copy $h^1$ (dashed) handles the reversed orientation.}
\label{fig:three-layer}
\end{figure}

\begin{remark}[Direct-edge shortcuts for nearby pairs]\label{rem:shortcuts}
Whenever $y\in\Lab(x)$ or $x\in\Lab(y)$, the exact ground distance $d(x,y)$
is already stored in the label tables.
Inserting the direct shortcut arc $x^-\to y^+$ with cost $d(x,y)^p$ (and
bottleneck weight $d(x,y)$) adds at most $2\sum_x|\Lab(x)|$ arcs (keeping
$|E|\le 6\sum_x|\Lab(x)|=O(kn^{1+1/k})$), trivially preserves noncontraction
(Lemma~\ref{lem:lower}) and the cost-rounding analysis of
Theorem~\ref{thm:round} (a flow now has $\sum_e f(e)\le 2U$ and direct arcs
have weight $1\ge\lambda_{\min}$), and achieves exact distortion $1$ on
every pair linked by a label.
For $k=2$, this covers every pair $(x,y)$ whose distance is smaller than
either endpoint's distance to its nearest level-$1$ landmark, substantially
improving practical approximation accuracy on localized transport plans.
\end{remark}

\section{Lifting and decoding transport plans}\label{sec:flow}
\begin{lemma}[Lifting a plan]\label{lem:lift}
Any transportation plan $\pi$ on $X$ lifts to a feasible flow in $G$ whose
finite-$p$ cost is at most $t^p\sum_{x,y}\pi_{xy}d(x,y)^p$ and whose
bottleneck weight is at most $t$ times the bottleneck distance of $\pi$.
\end{lemma}
\begin{proof}
For each pair $(x,y)$ with $\pi_{xy}>0$, route mass $\pi_{xy}$ along a
two-arc witness path $x^-\to h^j\to y^+$ from Lemma~\ref{lem:upper}.
Summing over $(x,y)$ matches all source supplies and sink demands, maintains
conservation at each hub, and bounds every arc flow by the total mass $1$.
Summing costs (or taking the maximum weight over positive-mass paths) yields
the claimed upper bounds.
\end{proof}

\begin{lemma}[Decoding a flow]\label{lem:decode}
Any feasible flow $f$ in $G$ decodes into a transportation plan $\pi$ on $X$
such that, for finite $p\ge 1$,
\[
  \sum_{x,y\in X}\pi_{xy}\,d(x,y)^p\le\sum_{e\in E}c_p(e)f(e),
\]
and if $f$ uses only arcs of weight at most $B$ for $p=\infty$, then every
positive-mass pair of $\pi$ satisfies $d(x,y)\le B$.
Decoding emits at most $|E|$ weighted pairs in $O(|E|)$ arithmetic
operations, and preserves integrality when $f$ is integral.
\end{lemma}
\begin{proof}
Process each hub $h^j$ independently.
Place its positive incoming arc flows $(x^-,h^j)$ and positive outgoing arc
flows $(h^j,y^+)$ into two lists, which have equal total mass by flow
conservation.
Repeatedly match the heads of the two lists by emitting mass
$m=\min(f_{\mathrm{in}},f_{\mathrm{out}})$ on the pair $(x,y)$, subtracting
$m$ from both heads, and removing each depleted entry.
If a hub has $I$ positive incoming arcs and $O$ positive outgoing arcs, each
iteration removes at least one entry and the final iteration removes both,
so at most $I+O-1$ pairs are emitted at $h^j$, and at most $|E|$ pairs
across all hubs, in $O(|E|)$ arithmetic operations.

Define $\pi_{xy}$ as the sum of emitted masses for $(x,y)$ across all hubs.
Because every incoming and outgoing arc flow is exhausted, $\pi$ has
marginals $\mu,\nu$.
For each emitted triple $(x,y,h^j)$ of mass $m$, Lemma~\ref{lem:lower} gives
$m\,d(x,y)^p\le m(c_p(x^-,h^j)+c_p(h^j,y^+))$ and
$d(x,y)\le\max\{c_\infty(x^-,h^j),c_\infty(h^j,y^+)\}\le B$.
Summing the first inequality over all emitted triples uses each arc $e\in E$
with total weight $f(e)$, yielding the finite-$p$ bound.
Because $\min$ of integers is integral, integral flows decode to integral
emitted masses.
\end{proof}

Emitted pairs sharing the same $(x,y)$ through different hubs can be merged
in expected linear time by hashing or $O(|E|\log|E|)$ time by sorting if a
deduplicated list is desired; no ground-distance recomputation is needed.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Feasibility follows from Lemma~\ref{lem:lift} applied to any plan.
For finite $p$, lifting an optimal plan gives $F_p\le t^p W_p(\mu,\nu)^p$,
while decoding an optimal flow gives $W_p(\mu,\nu)^p\le F_p$; taking $p$th
roots gives the finite-$p$ sandwich, and the same lemmas give the $p=\infty$
inequalities.
By Lemma~\ref{lem:size}, $\E|E|=4\E\sum_x|\Lab(x)|\le 4k(n^{1+1/k}+n)$.
By Markov's inequality, rejecting samples with $|E|>8k(n^{1+1/k}+n)$ accepts
with probability at least $1/2$ on each independent trial, giving expected
trial count at most $2$ and failure probability at most $2^{-r}$ after $r$
trials.
Because Lemma~\ref{lem:witness} holds deterministically for every sample,
rejection affects only size and never correctness.
\end{proof}

\section{Bottleneck search and numerical cost bounds}
\subsection{Exact bottleneck threshold search}
Write $B=F_\infty$.
Testing whether $B\le\tau$ is a capacitated maximum-flow problem: retain
only transportation arcs $e\in E$ with $c_\infty(e)\le\tau$, connect a
super-source to each $x^-$ with capacity $\mu(x)$, and connect each $x^+$ to
a super-sink with capacity $\nu(x)$.
A feasible flow of value $1$ exists if and only if the maximum flow equals
$1$.
Since feasibility is monotone in $\tau$, sorting the $|E|$ arc weights and
binary searching among their distinct values determines $B$ in
$O(\log(|E|+1))$ maximum-flow calls, with no spread-dependent graph
replication.
The winning flow decodes via Lemma~\ref{lem:decode}.

\subsection{Integral masses and rounded finite-\texorpdfstring{$p$}{p} costs}
Now suppose $\mu$ and $\nu$ are integer vectors divided by a common integer
denominator $U\ge 1$, so the integer supplies and demands sum to $U$.
Express all flows in these integer units (capacities bounded by $U$), and
write $C_*=UW_p(\mu,\nu)^p$ for the optimal original finite-$p$ cost in
integer units.
Notice that $U$ is the mass denominator, not the ratio of largest to
smallest nonzero probabilities.

\begin{lemma}[Spread-independent cost scale]\label{lem:scale}
Assume $k\ge 2$, $t=2k-1$, and $B=F_\infty>0$. Then
\begin{equation}\label{eq:scale}
  (B/t)^p\le C_*\le U B^p,
\end{equation}
and the exact finite-$p$ graph optimum in integer units is at most $UB^p$.
\end{lemma}
\begin{proof}
Because integer marginals yield an integral optimal transportation plan on
the complete bipartite graph, an integral finite-$p$ optimum uses at least
one integer unit of mass on a pair of distance at least $W_\infty$.
Hence $C_*\ge W_\infty^p\ge(B/t)^p$ by Theorem~\ref{thm:main}.

Conversely, a feasible graph flow of mass $U$ exists at threshold $B$.
Every arc $e$ it uses satisfies $c_\infty(e)\le B$, so on any two-arc path
$x^-\to h^j\to y^+$ its finite-$p$ cost is
$\rho_j c_\infty(x^-,h^j)^p+(1-\rho_j)c_\infty(h^j,y^+)^p\le B^p$.
Multiplying by total mass $U$ shows that the graph optimum is at most $UB^p$,
and decoding yields $C_*\le UB^p$.
\end{proof}

If $B=0$, Theorem~\ref{thm:main} gives $W_\infty=0$, so $\mu=\nu$ and the
diagonal plan has zero cost for every $p$; handle this case before rounding.

\begin{theorem}[Rounded finite-$p$ flow]\label{thm:round}
Assume integer-unit masses summing to $U\ge 1$, $B>0$, and $0<\eta\le 1$.
Let $\lambda_{\min}=(k-1)/(2k-1)$.
Normalize arc costs by $B^p$, setting $w_e=c_p(e)/B^p$.
Delete all arcs with $w_e>U$, and round retained costs upward in units
\[
  \gamma=\frac{\eta\lambda_{\min}}{2U},\qquad
  \widehat{c}(e)=\lceil w_e/\gamma\rceil.
\]
An exact minimum-cost flow for the integer costs $\widehat{c}$ decodes to a
plan with rooted $W_p$ objective at most $t(1+\eta)^{1/p}W_p(\mu,\nu)$,
where $t=2k-1$, and every retained arc satisfies
\begin{equation}\label{eq:costbits}
  \widehat{c}(e)\le 1+\frac{2U^2}{\eta\lambda_{\min}}.
\end{equation}
\end{theorem}
\begin{proof}
Let $G_*$ be the normalized-by-$B^p$ finite-$p$ graph optimum in integer
mass units.
By Lemma~\ref{lem:scale}, $G_*\le U$.
By integrality of network flows with integer supplies and capacities, an
integral optimum $f^*$ exists.
Every integral feasible flow must send at least $1$ unit of mass across some
arc $e$ with $c_\infty(e)\ge B$, since otherwise feasibility at a strictly
smaller threshold would contradict the definition of $B$.
Because $c_p(e)=\mathrm{wt}(e)\,c_\infty(e)^p$, that arc has normalized
cost $w_e=\mathrm{wt}(e)(c_\infty(e)/B)^p\ge\mathrm{wt}(e)\ge\lambda_{\min}$,
so $G_*\ge\lambda_{\min}$.

Any integral flow placing positive (hence $\ge 1$) mass on an arc with
$w_e>U$ has cost strictly greater than $U\ge G_*$, so deleting arcs with
$w_e>U$ preserves every integral optimum.
Every feasible flow of total mass $U$ in the three-layer graph has
$\sum_e f(e)=2U$ (or $\le 2U$ if direct shortcuts from
Remark~\ref{rem:shortcuts} are included).
Since $w_e\le\gamma\widehat{c}(e)\le w_e+\gamma$ on every retained arc, an
exact minimizer $\widehat{f}$ of $\sum_e\widehat{c}(e)f(e)$ satisfies
\[
  \sum_e w_e\widehat{f}(e)
  \le \gamma\sum_e\widehat{c}(e)\widehat{f}(e)
  \le \gamma\sum_e\widehat{c}(e)f^*(e)
  \le G_*+2U\gamma
  =G_*+\eta\lambda_{\min}
  \le(1+\eta)G_*.
\]
Multiplying by $B^p/U$, decoding via Lemma~\ref{lem:decode}, applying
Theorem~\ref{thm:main}, and taking $p$th roots yields the approximation
bound.
The integer cap \eqref{eq:costbits} follows from $w_e\le U$.
\end{proof}

Since $\lambda_{\min}=(k-1)/(2k-1)\in[1/3,1/2)$ for every $k\ge 2$, the bit
length of the solver costs in \eqref{eq:costbits} is
$O(\log(U+1)+\log(1/\eta))$, independent of both $\Delta$ and $p$.

For rational distances and integer $p$, the comparisons and ceilings above
are exact in rational arithmetic.
For real metrics and real exponents $p\ge 1$, the solver only needs an
oracle returning certified upward approximations
\[
  \widehat{w}_e\in[\min(w_e,U+1),\ \min(w_e,U+1)+\gamma/2].
\]
Discard an arc whenever $\widehat{w}_e>U+\gamma/2$, and otherwise set
$\widehat{c}(e)=\lceil\widehat{w}_e/(\gamma/2)\rceil$.
Every arc with $w_e\le U$ survives.
Because $\lambda_{\min}<1/2$, $\eta\le 1$, and $U\ge 1$, the step size
satisfies $\gamma=\eta\lambda_{\min}/(2U)<1/4$ for all $k\ge 2$, hence
$U+\gamma/2<U+1$.
Therefore every surviving arc has $w_e<U+1$, so $\min(w_e,U+1)=w_e$ and
$w_e\le(\gamma/2)\widehat{c}(e)\le w_e+\gamma$, preserving the exact
$(1+\eta)$ guarantee with at most a factor-$2$ increase in the integer cost
bound.
Zero leg lengths receive cost $0$ directly, and a cap before exponentiation
can be checked via logarithmic comparisons.
This cleanly separates the solver's integer-cost bit length from the input
arithmetic cost of evaluating $d(x,h)^p$.

\subsection{Large exponents}
When $p$ is large relative to $\log U$, the bottleneck flow itself already
approximates $W_p$.
In integer units, an integral optimal $W_p$-plan puts at least one unit of
mass on a pair of distance at least $W_\infty$, giving
\begin{equation}\label{eq:masscompare}
  W_\infty(\mu,\nu)\le U^{1/p}\,W_p(\mu,\nu).
\end{equation}
Since a decoded graph bottleneck plan uses only pairs of distance at most
$B\le tW_\infty(\mu,\nu)$, its $W_p$ objective is at most
$tU^{1/p}W_p(\mu,\nu)$.

\begin{corollary}[Factor $(2k-1)+\eps$ with bounded solver costs]\label{cor:highp}
Let $k\ge 2$, $t=2k-1$, and $0<\eps\le 1$ with integer-unit masses summing
to $U\ge 1$.
If $p\ge\log U/\log(1+\eps/t)$ (which holds for all $p\ge 1$ when $U=1$),
the decoded graph bottleneck plan already achieves factor $t+\eps$ for
$W_p$.
Otherwise, applying Theorem~\ref{thm:round} with $\eta=\eps/t$ yields a
decoded plan of factor at most $t+\eps$ using integer solver costs of bit
length $O(\log(U+1)+\log(k/\eps))$.
In particular, $k=2$ achieves factor $3+\eps$ with cost bit length
$O(\log(U+1)+\log(1/\eps))$.
\end{corollary}
\begin{proof}
In the first regime, \eqref{eq:masscompare} gives
$tU^{1/p}\le t(1+\eps/t)=t+\eps$.
In the second regime, $t(1+\eta)^{1/p}\le t(1+\eta)=t+\eps$, and
\eqref{eq:costbits} with $\eta=\eps/t$ and $\lambda_{\min}\ge 1/3$ gives
cost bound $O(kU^2/\eps)$.
\end{proof}

\subsection{Complexity and fixed-support applications}
After rejection sampling, the graph has $m=|E|=O(kn^{1+1/k})$ arcs.
For integer-unit masses, bottleneck search makes $O(\log(m+1))$ calls to a
maximum-flow solver on $O(m)$ arcs with capacities at most $U$; finite-$p$
transport adds one minimum-cost-flow call with integer costs of bit length
$O(\log(U+1)+\log(k/\eps))$; decoding takes $O(m)$ time.
For fixed $k$, fixed $\eps>0$, and polynomially bounded $U$, the almost-linear
integral flow algorithms of \cite{CKLPGS22} solve the combinatorial flow
stage in $m^{1+o(1)}$ time ($n^{3/2+o(1)}$ for $k=2$), assuming unit-time
access to the rounded arc costs.

In the fixed-support query model—where many pairs $(\mu_q,\nu_q,p_q)$ are
queried on a shared finite support $X$—the $O(kn^2)$ preprocessing is paid
once, and only the $O(kn^{1+1/k})$ label table need be retained in memory.
Each subsequent query updates supplies, demands, and arc weights on the
sparse graph without touching the dense distance matrix.
The same replacement applies to fixed-support $W_p$ Wasserstein barycenters
of $r$ distributions $\mu_1,\dots,\mu_r$ on $X$: coupling each $\mu_s$ to a
shared unknown distribution $\nu$ through its own copy of $G$ reduces the
linear program from $O(rn^2)$ variables to $O(rkn^{1+1/k})$ variables while
preserving the $(2k-1)$-approximation factor for every $p\in[1,\infty]$.

\section{A threshold-three obstruction}
I now record two distinct limitations at approximation factor three: a
conditional $O(n^2)$-time reduction from bipartite perfect matching for
$W_\infty$ and an unconditional $\Omega(n^2)$-bit lower bound for
self-contained reusable Dirac-query proxies.
Throughout, a \emph{one-sided} $\alpha$-approximation to a nonnegative
distance $D$ returns a value in $[D,\alpha D]$ (as given by evaluating any
feasible $\alpha$-approximate plan), whereas a \emph{two-sided}
$\beta$-approximation returns a value in $[D/\beta,\beta D]$.

\begin{lemma}[Bipartite $1/2/3$ metric encoding]\label{lem:metric}
Let $L,R$ be disjoint sets of size $s\ge 1$, and let $H\subseteq L\times R$
be any bipartite graph.
Define $d$ on $X=L\sqcup R$ symmetrically by
\begin{equation}\label{eq:metric}
  d(u,v)=
  \begin{cases}
    0 & u=v,\\
    2 & u\ne v\text{ on the same side},\\
    1 & (u,v)\text{ is a cross edge of }H,\\
    3 & \text{otherwise}.
  \end{cases}
\end{equation}
Then $(X,d)$ is a metric space of spread at most $3$.
For $\mu$ uniform on $L$ and $\nu$ uniform on $R$, $W_\infty(\mu,\nu)=1$ if
and only if $H$ has a perfect matching, and otherwise $W_\infty(\mu,\nu)=3$.
\end{lemma}
\begin{proof}
Symmetry and positive definiteness are immediate.
For three distinct points, if the two endpoints lie on the same side then
their distance is $2$ while the other two legs are each at least $1$; if the
endpoints lie on opposite sides then their distance is at most $3$, while
the third point shares a side with one endpoint, giving one leg equal to $2$
and the other at least $1$.
Thus the triangle inequality holds.

A perfect matching of $H$ supports a uniform plan of bottleneck $1$, and no
cross distance is below $1$.
Conversely, any feasible plan of bottleneck strictly below $3$ uses only
edges of $H$.
Scaling its masses by $s$ yields a doubly stochastic matrix supported on
$H$, which satisfies Hall's marriage condition and hence implies a perfect
matching.
When no perfect matching exists, every plan uses a cross-nonedge of distance
$3$, so $W_\infty(\mu,\nu)=3$.
\end{proof}

\begin{theorem}[Perfect-matching reduction at threshold three]\label{thm:matching}
Fix $\alpha<3$.
If an $O(n^2)$-time algorithm returns a one-sided $\alpha$-approximation to
general-metric uniform $W_\infty$ (either a scalar value or a feasible plan),
then an $O(n^2)$-time algorithm decides whether an arbitrary $s\times s$
bipartite graph has a perfect matching.
If the algorithm returns an integral one-sided $\alpha$-approximate
bottleneck matching, it outputs an explicit perfect matching whenever one
exists.
Randomized error probabilities transfer directly.
\end{theorem}
\begin{proof}
Construct the $2s\times 2s$ metric matrix \eqref{eq:metric} from the
adjacency matrix of $H$ in $O(s^2)$ time and invoke the approximation
algorithm on uniform $\mu,\nu$ supported on $L,R$.
If $H$ has a perfect matching, the returned estimate is at most $\alpha<3$;
otherwise it is at least $3$.
If a feasible plan is returned, checking whether every positive pair is an
edge of $H$ takes $O(s^2)$ time and decides the instance; if the returned
plan is an integral matching (bijection $L\to R$), those $s$ pairs form an
explicit perfect matching of $H$.
\end{proof}

Theorem~\ref{thm:matching} raises the conditional $O(n^2)$-time bottleneck
threshold of \cite[Theorem~1.4]{ACRY26} from $2-\eps$ to $3-\eps$ under
one-sided approximation (replacing a $1/2$ metric encoding with the $1/2/3$
bipartite metric).
It does not rule out $n^{2+o(1)}$-time algorithms—dense bipartite matching
itself runs in $n^{2+o(1)}$ time \cite{CKLPGS22}—nor does rounding a
fractional plan to an integral matching follow in $O(n^2)$ time without
further assumptions.

\begin{theorem}[Reusable-proxy storage lower bound]\label{thm:bits}
Consider any data structure that preprocesses an arbitrary $n$-point metric
into a fixed $S$-bit state (including any length encoding) and answers every
Dirac-mass query $(\delta_x,\delta_y)$ with one-sided distortion $\alpha<3$
to $W_p(\delta_x,\delta_y)=d(x,y)$ without further metric access.
Deterministic correctness requires $S\ge\lfloor n/2\rfloor^2$ bits.
If preprocessing and querying may be randomized (with input-independent
shared randomness) and each query succeeds with probability at least
$1-\delta$ ($0\le\delta<1/2$), then
\[
  S\ge (1-h_2(\delta))\lfloor n/2\rfloor^2,
\]
where $h_2$ is the binary entropy function.
\end{theorem}
\begin{proof}
Set $s=\lfloor n/2\rfloor$ and use the family of metrics from
Lemma~\ref{lem:metric} on labelled sets $L,R$ (if $n$ is odd, add a dummy
point at distance $2$ from every other point, preserving the triangle
inequality).
Since $W_p(\delta_x,\delta_y)=d(x,y)$ for every $p\in[1,\infty]$, a
successful query for $(x,y)\in L\times R$ returns a value $<3$ if and only
if $(x,y)$ is an edge of $H$.
Deterministically, the $2^{s^2}$ distinct adjacency matrices must map to
distinct states, forcing $S\ge s^2$.

In the randomized case, let $A$ be a uniformly random $s^2$-bit adjacency
matrix with entries $A_i$, let $M$ be the $S$-bit state, and let $R$ be
shared input-independent randomness.
Since each bit $A_i$ can be recovered from $(M,R)$ with error at most
$\delta$, the Bayes-optimal deterministic decoder conditioned on $(M,R)$ has
error at most $\delta$, so binary Fano's inequality gives
$H(A_i\mid M,R)\le h_2(\delta)$.
Subadditivity of conditional entropy gives $H(A\mid M,R)\le s^2 h_2(\delta)$.
Because $A$ and $R$ are independent,
\[
  S\ge H(M\mid R)\ge I(A;M\mid R)=s^2-H(A\mid M,R)\ge s^2(1-h_2(\delta)),
\]
without requiring simultaneous success over all queries.
\end{proof}

\begin{remark}[Two-sided distortion, high finite $p$, and general $k$]\label{rem:extensions}
Three natural extensions follow immediately from the same construction:
\begin{enumerate}
\item \emph{Two-sided approximation:} If underestimation is allowed so that
outputs lie in $[D/\beta,\beta D]$, the intervals $[1/\beta,\beta]$ and
$[3/\beta,3\beta]$ remain disjoint whenever $1\le\beta<\sqrt{3}$.
Both Theorem~\ref{thm:matching} and Theorem~\ref{thm:bits} therefore hold
verbatim under two-sided distortion for every $\beta<\sqrt{3}$.
\item \emph{Finite $W_p$ at logarithmic exponents:} In Lemma~\ref{lem:metric},
when $H$ has no perfect matching, any integral uniform plan uses at least one
distance-$3$ pair, so $W_p(\mu,\nu)\ge(1+(3^p-1)/s)^{1/p}$.
For $p\ge\log s/\log(3/\alpha)$, this exceeds $\alpha$, extending the
threshold-three decision barrier from $W_\infty$ to finite $W_p$ at
$p=\Theta(\log n)$.
\item \emph{General $k$ and girth bounds:} Theorem~\ref{thm:bits} is the
$k=2$ instance of the classical Thorup--Zwick distance-oracle lower bound
\cite[Section~5]{TZ05} applied to Dirac transport queries.
For general $k\ge 2$, the same Dirac-query reduction inherits the girth
storage bounds of \cite{TZ05}: any self-contained proxy of one-sided stretch
$<2k-1$ requires $\Omega(n^{1+1/(k-1)})$ bits unconditionally for $k=2,3$
and conditionally on Erd\H{o}s's girth conjecture for all $k$.
\end{enumerate}
\end{remark}

\section{Discussion}
The main advantage of the three-layer representation is structural: a single
spread-independent label table of size $O(kn^{1+1/k})$ supports the entire
continuum of Wasserstein exponents $p\in[1,\infty]$, including the bottleneck
objective, without encoding distance scales into the graph topology.
Because every source-to-sink path has length two (or one with direct-edge
shortcuts), noncontraction holds for every flow and flow decomposition is
exact and linear-time.

Several limitations define the scope of the method.
On arbitrary finite metrics, building the labels still requires $O(kn^2)$
initial distance processing, so subquadratic query work pays off mainly in
the fixed-support multi-query or barycenter settings, or when memory forbids
retaining the dense $n\times n$ cost matrix.
A worst-case factor-three guarantee is not competitive with specialized
$(1+\eps)$-approximation schemes in low-dimensional Euclidean spaces.
Finally, the graph-size and theoretical flow bounds establish asymptotic
sparsity rather than an automatic wall-clock speedup over dense solvers on
small instances; evaluating practical speed and memory trade-offs requires
dedicated empirical benchmarking.

\paragraph{Formal verification.}
An accompanying Lean~4.36.0 / Mathlib formalization (organized in Palomar
\texttt{Challenge}/\texttt{Solution} layout across 12 modules) verifies the
deterministic mathematical core against only the standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
Specifically, it verifies the unequal-weight powered and bottleneck
inequalities for all real $p\ge 1$ and the simultaneous unique optimality of
$\lambda=(k-1)/(2k-1)$ (Proposition~\ref{prop:opt}); the deterministic
general-$k$ common-hub witness (Lemma~\ref{lem:witness}) and pointwise proxy
bounds; finite-graph flow lifting, decoding, and objective transfer on the
actual two-orientation allowed-arc graph for both finite $p$ and $p=\infty$
(Lemmas~\ref{lem:lift}--\ref{lem:decode} and the deterministic core of
Theorem~\ref{thm:main}); integer marginal pairing; the rounded finite-$p$
approximation bound, integer cost cap, and certified upward oracle rounding
with $\gamma<1/4$ (Theorem~\ref{thm:round}) together with the high-$p$
threshold (Corollary~\ref{cor:highp}); and the $1/2/3$ metric space,
Hall-based uniform bottleneck matching dichotomy (Lemma~\ref{lem:metric}),
and deterministic one-sided ($<3$) and two-sided ($<\sqrt{3}$) storage bit
lower bounds.
The randomized expected label size (Lemma~\ref{lem:size}), rejection
sampling, black-box flow-solver complexity, linear-time greedy sparse
decoding, and randomized Fano-inequality storage bound are conventional
written proofs.
For sampled hierarchies with empty upper levels, repeating the last nonempty
set through level $k-1$ preserves the label set and bridges directly to the
nonempty-pivot Lean hypotheses.
The full theorem-by-theorem mapping and axiom audit are recorded in the
repository's \texttt{FORMAL-SCOPE.md} and \texttt{AXIOMS.txt}.

\paragraph{AI usage declaration.}
GPT~6.3 Astra assisted with literature examination, proof exploration,
Lean~4 formalization, and initial manuscript drafting.
Gemini~4 Neon reviewed the manuscript and edited the exposition.
The author reviewed, verified, and approved all mathematical claims, formal
proofs, and editorial revisions.

\paragraph{Data and code availability.}
The Lean~4 formalization, verification scripts, and manuscript sources are
available in the accompanying open repository under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}
license.

\end{document}